\documentclass[12pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathrsfs}
\usepackage[left=2.5cm,right=2.2cm,
top=2.5cm,bottom=3.5cm]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}

\title{On Pe{\l}czy\'nski's question concerning
the isomorphism of $C^1$ spaces}
\author{Artem Skvortsov}

\begin{document}
\maketitle

\section*{Preface}

There is a longstanding question concerning the
isomorphism of the spaces $C^1(I^n)$ for different
values of $n$, where $I=[0,1]$.
Despite numerous results on the isomorphic
classification of function spaces, such as
Milutin's theorem and the classification of spaces
of continuous functions on ordinal compacta,
the question of smooth function spaces over
domains of different dimensions remained open
for a long time.

\section{Preliminary remarks}

We shall use the elementary fact that
\[
C^1(I^n)\cong C^1(I^n)/\mathbb R.
\]

Throughout the paper, we put
\[
X_n=C^1(I^n)/\mathbb R,
\qquad
\|f\|_{X_n}=\|\nabla f\|_\infty.
\]
Whenever necessary, elements of $X_n$ are
identified with their representatives vanishing
at the origin.

\begin{theorem}
If $m>n$, there is no bounded linear surjective
operator
\[
T:C^1(I^n)\longrightarrow C^1(I^m).
\]
In particular,
\[
C^1(I^n)\cong C^1(I^m)
\quad\Longleftrightarrow\quad n=m.
\]
\end{theorem}

It suffices to prove that there is no bounded
linear surjection $T:X_n\to X_m$.

\section{Representation of an operator by a measure}

\begin{lemma}
For every bounded linear operator $T:X_n\to X_m$,
there exist a finite positive measure $E$ on
$I^m\times I^n$ and a bounded measurable matrix
field
\[
B:I^m\times I^n\longrightarrow
\mathcal L(\mathbb R^n,\mathbb R^m),
\]
such that, for every $\alpha\in C(I^m)$ and
$f\in X_n$,
\begin{equation}\label{representation}
\boxed{
\int_{I^m}\alpha(x)\nabla(Tf)(x)\,dx
=
\int_{I^m\times I^n}
\alpha(x)B(x,y)\nabla f(y)\,dE(x,y).
}
\end{equation}
Moreover, the projection of $E$ onto the first
coordinate is absolutely continuous with respect
to Lebesgue measure.
\end{lemma}

\begin{proof}
Since a function is determined by its gradient
up to an additive constant, the bounded operator
\[
S(\nabla f)=\nabla(Tf)
\]
is well defined.

On functions of the form
\[
H(x,y)=\sum_j\alpha_j(x)\nabla f_j(y),
\]
consider the linear map
\[
\Lambda(H)=
\sum_j\int_{I^m}
\alpha_j(x)S(\nabla f_j)(x)\,dx.
\]

We immediately have the estimate
\[
|\Lambda(H)|
\leq \|T\|\int_{I^m}
\sup_{y\in I^n}|H(x,y)|\,dx.
\]

By the Hahn--Banach theorem, we extend the
coordinates of $\Lambda$ to the space of
continuous vector fields on $I^m\times I^n$,
preserving the corresponding estimates.

In particular, the extended functionals are
bounded with respect to the uniform norm and
hence, by the Riesz representation theorem,
are represented by measures.

Let $E$ be the sum of the total variations of
these measures, and let $B$ be the corresponding
matrix of Radon--Nikodym derivatives.

Note that the original estimate was obtained
in the integral norm with respect to $x$,
rather than in the uniform norm.
Consequently, by considering functions supported
in $U\times I^n$, we obtain
\[
E(U\times I^n)\leq C\|T\||U|.
\]
It follows that the first marginal of $E$ is
absolutely continuous with respect to Lebesgue
measure.
\end{proof}

\section{Direction of oscillations}

Fix $d\in S^{m-1}$ and an arbitrary bounded
sequence $(f_k)$ in $X_n$.

Put
\[
h_k(x,y)=
\cos\langle kd,x\rangle\,\nabla f_k(y).
\]

The sequence $(h_k)$ is bounded in
$L^\infty(E;\mathbb R^n)$.
By the separability of $L^1(E)$, we may extract
a weak$^*$ convergent subsequence.

\begin{lemma}
If, along some subsequence,
\[
h_k\overset{*}{\rightharpoonup}h,
\]
then
\[
\boxed{Bh\in\mathbb R d\qquad E\text{-a.e.}}
\]
\end{lemma}

\begin{proof}
Take $v\perp d$.
We need to show that $\langle v,Bh\rangle=0$
almost everywhere.

To this end, take
$\alpha\in\mathscr D((0,1)^m)$ and
$\beta\in\mathscr D(\mathbb R^n)$, and consider
the integral
\[
\int\alpha(x)\beta(y)
\langle v,Bh_k\rangle\,dE.
\]

At this point, all we can really do with the
matrix $B$ is return to the operator $T$ via
formula \eqref{representation}.

To do so, we bring $\beta$ inside the gradient
using the Leibniz rule:
\[
\beta\nabla f_k
=\nabla(\beta f_k)-f_k\nabla\beta.
\]

Thus, the integral under consideration is equal to
\begin{align*}
&\int\alpha(x)\cos\langle kd,x\rangle
\langle v,B\nabla(\beta f_k)\rangle\,dE\\
-&\int\alpha(x)\cos\langle kd,x\rangle
f_k(y)\langle v,B\nabla\beta\rangle\,dE.
\end{align*}

We shall show that both terms tend to zero.

By formula \eqref{representation}, the first
integral is equal to
\[
\int_{I^m}
\alpha(x)\cos\langle kd,x\rangle
\partial_v T(\beta f_k)(x)\,dx.
\]

Integrating by parts in the direction $v$ and
using the fact that $v\perp d$, we obtain
\[
-\int_{I^m}
\partial_v\alpha(x)\cos\langle kd,x\rangle
T(\beta f_k)(x)\,dx.
\]

Here we choose the representatives of
$T(\beta f_k)$ vanishing at the origin.

\noindent
\underline{We now use the standard Fourier decay
estimate for $C^1$ functions.}

Indeed, integrating by parts once more,
this time in the direction $d$, we obtain
\[
\frac1k\int_{I^m}
\sin\langle kd,x\rangle
\partial_d\bigl(
\partial_v\alpha\cdot T(\beta f_k)
\bigr)(x)\,dx.
\]

Since the sequence $T(\beta f_k)$ is uniformly
bounded in $C^1$, this expression is
$O(k^{-1})$ and hence tends to zero.

Consider now the second integral.
For every fixed continuous function $g$, the
projection of the measure
\[
g(y)\alpha(x)\langle v,B\nabla\beta\rangle
\,dE(x,y)
\]
onto the first coordinate is absolutely
continuous with respect to Lebesgue measure.

Therefore, by the Riemann--Lebesgue lemma,
\[
\int\cos\langle kd,x\rangle
g(y)\alpha(x)
\langle v,B\nabla\beta\rangle\,dE
\longrightarrow0.
\]

But the sequence $(f_k)$ is relatively compact
in the uniform norm by the Arzel\`a--Ascoli
theorem. Since the functionals under consideration
are uniformly bounded, the convergence is
uniform on this family.

Consequently, the second integral also tends
to zero.

We have thus shown that
\[
\int\alpha(x)\beta(y)
\langle v,Bh_k\rangle\,dE\longrightarrow0.
\]

Passing to the weak$^*$ limit, we obtain
\[
\int\alpha(x)\beta(y)
\langle v,Bh\rangle\,dE=0.
\]

Since $E(\partial I^m\times I^n)=0$, the linear
span of such products is dense in $L^1(E)$.

Consequently,
\[
\langle v,Bh\rangle=0
\qquad E\text{-a.e.}
\]

Taking $v$ from a basis of $d^\perp$, we conclude
that $Bh\in\mathbb R d$ almost everywhere.
\end{proof}

\section{Proof of the theorem}

Suppose now that $m>n$.

For every pair $(x,y)$, the space
$\operatorname{Im}B(x,y)$ has dimension at most
$n$, and therefore
\[
\sigma_{m-1}\bigl(
\operatorname{Im}B(x,y)\cap S^{m-1}
\bigr)=0,
\]
where $\sigma_{m-1}$ denotes spherical measure.

The set
\[
\{(x,y,d):d\in\operatorname{Im}B(x,y)\}
\]
is measurable, since membership in the image
can be expressed in terms of the distance
\[
\operatorname{dist}(d,\operatorname{Im}B)
=\inf_{a\in\mathbb Q^n}|d-Ba|.
\]

By Fubini's theorem, there exists a direction
$d\in S^{m-1}$ such that
\[
\boxed{
d\notin\operatorname{Im}B(x,y)
\qquad E\text{-a.e.}
}
\]

Choose
\[
\rho\in\mathscr D((0,1)^m),
\qquad \rho\geq0,\qquad \int\rho=1,
\]
and put
\[
F_{k,d}(x)=
\rho(x)\cos\langle kd,x\rangle\,d,
\qquad
\mu_{k,d}=-\operatorname{div}F_{k,d}.
\]

The corresponding functional on $X_m$ is given by
\[
\mu_{k,d}(g)=
\int_{I^m}\rho(x)\cos\langle kd,x\rangle
\langle d,\nabla g(x)\rangle\,dx.
\]

Suppose that $T$ is surjective.
Consider the functions
\[
g_k(x)=\frac{\sin\langle kd,x\rangle}{k}.
\]

We have $\|g_k\|_{X_m}\leq1$ and
\begin{equation}\label{nonzero}
\underline{
\mu_{k,d}(g_k)
=\int\rho(x)\cos^2\langle kd,x\rangle\,dx
\longrightarrow\frac12.
}
\end{equation}

By the open mapping theorem, there exist
uniformly bounded elements $f_k$ of $X_n$
such that $Tf_k=g_k$.

As before, put
\[
h_k(x,y)=\cos\langle kd,x\rangle\,\nabla f_k(y)
\]
and extract a weak$^*$ convergent subsequence
with limit $h$.

By the second lemma, $Bh\in\mathbb R d$
almost everywhere.
However, by our choice of $d$,
\[
\operatorname{Im}B(x,y)\cap\mathbb R d=\{0\}
\qquad E\text{-a.e.}
\]

It follows that $Bh=0$ almost everywhere.

Finally, by the first lemma, along the chosen
subsequence we have
\begin{align*}
\mu_{k,d}(Tf_k)
&=\int\rho(x)\langle d,Bh_k\rangle\,dE\\
&\longrightarrow
\int\rho(x)\langle d,Bh\rangle\,dE=0.
\end{align*}

But $Tf_k=g_k$, contradicting
\eqref{nonzero}.

This completes the proof. \qed


\begin{thebibliography}{9}

\bibitem{Hamad1}
S. Hamad,
\textit{The dimension of a Euclidean space is
determined by the isomorphic structure of its
Lipschitz-free space},
2026.
\url{https://hexagonmath.org/2611.01083v1}

\bibitem{Hamad2}
S. Hamad,
\textit{Isomorphisms determine the differentiability
order and Euclidean dimension of Sobolev spaces},
2026.
\url{https://hexagonmath.org/2612.00947v1}

\end{thebibliography}
\end{document}